\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator*{\argmin}{arg\,min}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\FW}{\mathrm{FW}}
\hypersetup{pdftitle={The Sharp Second-Order Term in the Worst-Case Objective Error of Frank-Wolfe},
            pdfauthor={Yiheng Fang}}

\title{The Sharp Second-Order Term in the Worst-Case Objective Error of Frank--Wolfe}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the worst-case objective error after \(N\) iterations of
the Frank--Wolfe method with step sizes \(2/(k+1)\), starting at \(k=1\).
For convex functions with globally \(1\)-Lipschitz gradient on Euclidean
spaces and compact convex feasible sets of diameter at most one, the
supremum over all finite dimensions, initial points, and exact oracle
choices is
\(N^{-1}-\sqrt{2}\,N^{-3/2}+o(N^{-3/2})\).
The leading term halves the classical upper bound asymptotically.
To obtain the correction, we retain two quadratic terms in the descent
estimate and eliminate the gradients. The diameter constraint then
reduces the problem to a trace bound for the inverse of a tridiagonal
matrix. We construct matching examples using squared distance to a
polytope. The prescribed projections smooth the coefficients of the
Frank--Wolfe iterates over a range of order \(\sqrt{k}\) at iteration \(k\).
\end{abstract}



\section{Introduction}

The Frank--Wolfe method \cite{FrankWolfe1956} minimizes a smooth convex
function over a compact convex set using one linear minimization per
iteration. With the standard predetermined step sizes, its classical
objective error bound after \(N\) iterations is \(2LD^2/(N+2)\), where
\(L\) bounds the Lipschitz constant of the gradient and \(D\) bounds the
diameter of the set \cite[Theorem~1]{Jaggi2013}. Numerical performance
estimates for the same step sizes show a substantial discrepancy.
Taylor, Hendrickx, and Glineur
\cite[Section~4.4 and Figure~3(a)]{TaylorComposite} computed worst-case
bounds for up to \(100\) iterations and reported improvements by factors
between two and three over the classical guarantee. We determine the
limiting factor and the first correction to it.

\subsection{Problem and result}

Let \(C\) be a nonempty compact convex subset of a finite-dimensional
Euclidean space \(\mathcal H\), with \(\diam C\le 1\). Let
\(f\colon\mathcal H\to\R\) be convex and differentiable, with
\[
  \norm{\nabla f(x)-\nabla f(y)}\le \norm{x-y}
  \qquad (x,y\in\mathcal H).
\]
Given \(x_0\in C\), for each \(k=1,\ldots,N\) take
\begin{equation}\label{eq:fw}
  s_k\in\argmin_{s\in C}\ip{\nabla f(x_{k-1})}{s},
  \qquad
  x_k=(1-\gamma_k)x_{k-1}+\gamma_k s_k,
  \qquad \gamma_k=\frac{2}{k+1}.
\end{equation}
Define the worst-case final objective error by
\begin{equation}\label{eq:worst}
  W_N=\sup\bigl\{f(x_N)-\min_{x\in C}f(x)\bigr\},
\end{equation}
where the supremum ranges over all such \(\mathcal H,C,f,x_0\) and
all choices permitted by \eqref{eq:fw}. In particular, the dimension
may depend on \(N\). The performance measure in \eqref{eq:worst} is
primal suboptimality. The linear oracle gap
\(\max_{s\in C}\ip{\nabla f(x_N)}{x_N-s}\) is a different quantity.

\begin{theorem}\label{thm:main}
For the iteration \eqref{eq:fw},
\[
  W_N=\frac{1}{N}-\frac{\sqrt{2}}{N^{3/2}}+o(N^{-3/2})
  \qquad (N\to\infty).
\]
In particular, \(c_{\FW}=\lim_{N\to\infty}N^{3/2}(1/N-W_N)=\sqrt{2}\).
\end{theorem}

For arbitrary \(L,D>0\), the corresponding supremum is \(LD^2 W_N\).
Indeed, the change of variables \(x=Du\) replaces \(C\) by \(C/D\)
and \(f\) by \(u\mapsto f(Du)/(LD^2)\), preserving the oracle choices
under the same change of variables. The transformation is reversible.
The theorem thus gives the relative size of the classical guarantee as
\[
  \frac{2/(N+2)}{W_N}
    =2+\frac{2\sqrt{2}}{\sqrt N}+o(N^{-1/2}).
\]
In particular, the ratio approaches two from above.

\subsection{Related work and proof strategy}

Drori and Teboulle \cite{DroriTeboulle2014} formulated the analysis of
first-order methods as an optimization problem over problem instances
and trajectories. Smooth convex interpolation gives finite constraints
on the values and gradients along such trajectories
\cite{TaylorInterpolation}. The composite framework of
\cite{TaylorComposite} includes linear minimization over a bounded
convex set. Luner and Grimmer \cite{LunerGrimmer2026} developed
interpolation conditions for structured sets and applied them to
Frank--Wolfe performance estimation. In a related algorithm design
problem, He, Mo, and Wang \cite{HeMoWang2026} constructed projection-free
methods with Euclidean guarantees having leading coefficient
\(1+\varepsilon\) for any \(\varepsilon>0\) in the present normalization.
Theorem~\ref{thm:main} concerns the fixed classical iteration
\eqref{eq:fw} and gives matching upper and lower bounds to two orders.

The starting point is the identity
\begin{equation}\label{eq:mean}
  A_i=\frac{i(i+1)}2,\qquad
  A_i x_i=A_{i-1}x_{i-1}+i s_i=\sum_{l=1}^i l s_l \qquad (i\ge 1),
\end{equation}
where \(A_0=0\). The weighted variance of the oracle points about
\(x_i\) is at most \(1/2\). Summing its recursion already reduces the
leading coefficient of the classical upper bound to one. To see the
next term, we keep the squared gradient differences in two applications
of smooth convex interpolation. Minimizing the resulting quadratic
expression over the gradients couples the oracle steps through the inverse
of a tridiagonal matrix. Its nonnegative entries allow a pairwise
diameter estimate, with a saving on the diagonal because a point has
zero distance from itself.

Section~\ref{sec:upper} shows that half the trace enters the upper
bound for \(A_N W_N\) with a negative sign. We bound the trace from
below by \(\sqrt{2N}+o(\sqrt N)\). Near index \(i\), an exponential with
decay length \(\sqrt{i/2}\) gives the required diagonal estimate.
Section~\ref{sec:profile} uses the same exponential to smooth the cutoff
at \(l=i\) in the coefficients of \eqref{eq:mean}. We realize the
smoothed vectors, with a small correction, as projections onto a
single convex hull. Section~\ref{sec:lower} uses the squared distance
to this hull to prescribe the gradients. A linear term in one additional
coordinate makes the desired oracle choices feasible and supplies the
leading contribution to the error.

\section{The upper bound}\label{sec:upper}

Fix a trajectory and a minimizer \(x_*\in C\). Write
\[
  h_i=f(x_i)-f(x_*),\quad g_i=\nabla f(x_i)-\nabla f(x_*),\quad
  y_i=s_i-x_{i-1},\quad w_i=\frac{i}{i+1},
\]
with \(y_i,w_i\) defined for \(i\ge1\). All constants in this section
are independent of the dimension and of the trajectory.

\subsection{Descent and weighted variance}

\begin{lemma}\label{lem:descent}
Define
\[
 \mathcal P_N=\sum_{i=1}^N\left(
  w_i\left\|y_i-\frac{i+1}{2}(g_i-g_{i-1})\right\|^2
  +\frac{i}{2}\norm{g_{i-1}}^2\right).
\]
Then
\begin{equation}\label{eq:descent}
 A_Nh_N+\mathcal P_N\le \sum_{i=1}^N w_i\norm{y_i}^2.
\end{equation}
\end{lemma}

\begin{proof}
We use the smooth convex interpolation inequality
\begin{equation}\label{eq:interp}
 f(a)\ge f(b)+\ip{\nabla f(b)}{a-b}
             +\tfrac12\norm{\nabla f(a)-\nabla f(b)}^2.
\end{equation}
Indeed, \(\psi(x)=f(x)-\ip{\nabla f(b)}{x}\) is minimized at \(b\).
Integrating the Lipschitz gradient along the step from \(a\) to
\(a-\nabla\psi(a)\) gives
\(\psi(b)\le\psi(a-\nabla\psi(a))\le\psi(a)-\norm{\nabla\psi(a)}^2/2\).
This use of the gradient step is valid on the whole space.

Put \(\Delta_i=x_i-x_{i-1}\). Apply \eqref{eq:interp} at
\((a,b)=(x_{i-1},x_i)\) and complete the square to obtain
\[
 h_i-h_{i-1}
 \le \ip{\nabla f(x_{i-1})}{\Delta_i}+\tfrac12\norm{\Delta_i}^2
       -\tfrac12\norm{\Delta_i-(g_i-g_{i-1})}^2.
\]
The oracle comparison with \(x_*\) and \eqref{eq:interp} at
\((x_*,x_{i-1})\) give
\[
 \ip{\nabla f(x_{i-1})}{y_i}
 \le \ip{\nabla f(x_{i-1})}{x_*-x_{i-1}}
 \le -h_{i-1}-\tfrac12\norm{g_{i-1}}^2.
\]
Substitute \(\Delta_i=\gamma_i y_i\) and multiply by \(A_i\).
Since \(A_i(1-\gamma_i)=A_{i-1}\), \(A_i\gamma_i=i\), and
\(A_i\gamma_i^2/2=w_i\), summation proves \eqref{eq:descent}.
\end{proof}

Define the variance and its deficit by
\[
  V_i=\frac1{A_i}\sum_{l=1}^i l\norm{s_l-x_i}^2,\qquad D_i=\tfrac12-V_i.
\]
By \eqref{eq:mean},
\[
 V_i=\frac{1}{2A_i^2}\sum_{l,j=1}^i lj\norm{s_l-s_j}^2\le\tfrac12,
\]
so \(D_i\ge0\). Expanding the variance about \(x_{i-1}\) gives
\begin{equation}\label{eq:variance}
 V_i=(1-\gamma_i)V_{i-1}+\gamma_i(1-\gamma_i)\norm{y_i}^2
 \qquad(i\ge2).
\end{equation}
Equivalently, \(w_i\norm{y_i}^2=A_i V_i/(i-1)-iV_{i-1}/2\).
Since \(V_1=0\) and \(\norm{y_1}\le1\), summing yields, for \(N\ge2\),
\begin{align}
 \sum_{i=1}^N w_i\norm{y_i}^2
 &\le \tfrac12+\sum_{i=2}^{N-1}\left(\tfrac12+\frac1{i-1}\right)V_i
        +\left(\frac N2+\frac{N}{N-1}\right)V_N \notag\\
 &\le \frac N2+O(\log N)-\frac N2D_N. \label{eq:budget}
\end{align}

Together, Lemma~\ref{lem:descent} and \eqref{eq:budget} already give
\(W_N\le 1/N+O(N^{-2}\log N)\).
Our goal is \(A_N h_N\le N/2-\sqrt{N/2}+o(\sqrt N)\).
We may therefore restrict attention to trajectories satisfying
\(A_N h_N\ge N/2-2\sqrt N\). For all such trajectories,
\eqref{eq:descent} and \eqref{eq:budget} imply
\begin{equation}\label{eq:near}
 D_N=O(N^{-1/2}),\qquad \mathcal P_N=O(\sqrt N).
\end{equation}
We assume \(N\ge4\) in the remainder of this section.

\subsection{Eliminating the gradients}

Let \(n=N-1\). For arrays of vectors in \(\mathcal H\) we use the sum
inner product. Scalar matrices act on the array indices. Set
\(g=(g_0,\ldots,g_n)\), \(y=(y_1,\ldots,y_n)\), and define
\[
 (Bg)_i=\frac{i+1}{2}(g_i-g_{i-1}),\qquad
 R=\diag_{0\le j\le n}\bigl((j+1)/2\bigr),\qquad
 W=\diag_{1\le i\le n}(w_i).
\]
The matrices
\[
 T=W^{-1}+BR^{-1}B^\top,\qquad M=T^{-1}
\]
are positive definite. Dropping only the \(i=N\) residual square from
\(\mathcal P_N\) gives, for any array \(v\) of length \(n\),
\begin{align*}
 \mathcal P_N
 &\ge \ip{y-Bg}{W(y-Bg)}+\ip{g}{Rg}\\
 &\ge 2\ip{v}{y}-\ip{v}{Tv}.
\end{align*}
The second inequality follows by completing squares against \(W^{-1}v\)
and \(R^{-1}B^\top v\), respectively. Taking \(v=My\) gives
\(\mathcal P_N\ge\ip{y}{My}\). Since \(w_i\le1\) and \(\norm{y_N}\le1\),
\eqref{eq:descent} and \eqref{eq:near} now imply
\begin{equation}\label{eq:matrixbound}
  \ip{y}{My}=O(\sqrt N),\qquad
  A_N h_N\le 1+\ip{y}{(I-M)y}.
\end{equation}

The diagonal entries of \(T\) are
\[
 T_{ii}=\frac{i+1}{i}+\frac{(i+1)^2}{4}
                 \left(\frac2i+\frac2{i+1}\right)
       =i+\frac52+\frac{3}{2i}.
\]
The only nonzero off-diagonal entries are
\(T_{i,i+1}=T_{i+1,i}=-a_i\), where \(a_i=(i+2)/2\).
Hence for \(v\in\R^n\),
\begin{equation}\label{eq:energy}
 v^\top Tv=\sum_{i=1}^n\left(1+\frac{3}{2i}\right)v_i^2+
 v_1^2+\frac{n+2}{2}v_n^2+
 \sum_{i=1}^{n-1}a_i(v_{i+1}-v_i)^2.
\end{equation}

\begin{lemma}\label{lem:rows}
The entries of \(M\) are nonnegative. Its row sums \(u=M\one\)
satisfy \(0\le u\le\one\) entrywise. With \(\ell=\one-u\),
\begin{equation}\label{eq:rowloss}
 \sum_{i=1}^n\ell_i=O(\sqrt n),\qquad
 \sum_{i=1}^n\frac{n-i}{n}\ell_i=O(\log n).
\end{equation}
\end{lemma}

\begin{proof}
If \(v_i\) is a negative minimum, each incident edge in
\eqref{eq:energy} contributes a nonpositive term to \((Tv)_i\),
and the diagonal potential contributes a strictly negative term.
Thus \(Tv\ge0\) implies \(v\ge0\). Applying this to the columns of
\(M\) gives entrywise nonnegativity. As \(T\one\ge\one\), we also have
\(u\le\one\).

Completing the square gives
\[
 \sum_i\ell_i=\min_{v\in\R^n}
 \left\{\norm{\one-v}^2+v^\top(T-I)v\right\},
\]
with minimizer \(u\). Test \(v_i=\min\{1,(n-i)/\sqrt n\}\).
At most \(\sqrt n+1\) entries differ from one. The same number of
edges suffice to cover all nonzero differences, each of magnitude at
most \(1/\sqrt n\). Thus the error and the edge energy are both
\(O(\sqrt n)\). Since \(v_n=0\), the remaining terms are \(O(\log n)\).

For \(b_i=(n-i)/n\), symmetry and \(Tu=\one\) give
\(\ell^\top b=u^\top(T-I)b\). The potential and endpoint terms in
this expression are \(O(\log n)\) since \(b_n=0\) and \(0\le u_i\le1\).
The edge part of \((T-I)b\) has interior entries
\((a_i-a_{i-1})/n=1/(2n)\) and endpoint entries \(a_1/n\) and
\(-a_{n-1}/n\). Its contribution is bounded. This proves
\eqref{eq:rowloss}.
\end{proof}

\subsection{From moving centers to pairwise distances}

The vectors \(y_i=s_i-x_{i-1}\) have different centers. To use the
diameter constraint on the \(s_i\), we first isolate the part of
\(I-M\) with zero row sums. Write
\[
 U=\diag(u),\qquad L=U-M,\qquad X_i=x_{i-1},\qquad
 s=(s_1,\ldots,s_n)=y+X.
\]
For every array \(Z\), symmetry gives
\[
 \ip{Z}{LZ}=\tfrac12\sum_{i,j=1}^n M_{ij}\norm{Z_i-Z_j}^2\ge0.
\]
In particular the diagonal terms vanish, and hence
\begin{equation}\label{eq:diam}
 \ip{s}{Ls}\le\tfrac12\left(\sum_{i=1}^n u_i-\tr M\right).
\end{equation}
We will use the following identity to bound the effect of replacing
\(s\) by \(y\).

\begin{lemma}\label{lem:centers}
For every array \(Z\) of length \(n\),
\begin{equation}\label{eq:centers}
 \ip{LZ}{T LZ}+\ip{Z}{LZ}
 =\sum_{i=1}^{n-1}a_i u_i u_{i+1}\norm{Z_{i+1}-Z_i}^2.
\end{equation}
\end{lemma}

\begin{proof}
Expanding \(L=U-M\) and using \(TM=I\) reduces the left side to
\(\ip{UZ}{T UZ}-\ip{UZ}{Z}\). Since \(Tu=\one\), the second term is
\(\sum_i u_i(Tu)_i\norm{Z_i}^2\). The diagonal terms cancel in the
difference. For each adjacent pair the remaining contribution is
\[
  a_i u_i u_{i+1}
  \bigl(\norm{Z_i}^2+\norm{Z_{i+1}}^2-2\ip{Z_i}{Z_{i+1}}\bigr).
\]
Summing proves the identity.
\end{proof}

Apply Lemma~\ref{lem:centers} with \(Z=X\).
Since \(\norm{X_{i+1}-X_i}\le2/(i+1)\), the right side of
\eqref{eq:centers} is \(O(\log n)\). Both terms on the
left are nonnegative. By Cauchy--Schwarz in the dual quadratic forms
\(M\) and \(T\), and by \eqref{eq:matrixbound},
\[
 |\ip{y}{LX}|
 \le \ip{y}{My}^{1/2}\ip{LX}{T LX}^{1/2}
 =O\bigl(N^{1/4}\sqrt{\log N}\bigr)=o(\sqrt N).
\]
Expanding \(\ip{s}{Ls}\) and using \eqref{eq:diam} thus gives
\begin{equation}\label{eq:Lbound}
 \ip{y}{Ly}\le\tfrac12\left(\sum_i u_i-\tr M\right)+o(\sqrt N).
\end{equation}

It remains to control the diagonal part \(I-U\). For \(i\ge2\),
averaging squared distances to earlier points gives
\[
 \norm{y_i}^2+V_{i-1}
  =\frac{1}{A_{i-1}}\sum_{j=1}^{i-1}j\norm{s_i-s_j}^2\le1.
\]
Also, \eqref{eq:variance} gives
\(\lvert V_k-V_{k-1}\rvert\le3/(k+1)\) for \(k\ge2\).
Summing backwards from \(N\) when \(i\ge N/2\), and using
\(\norm{y_i}\le1\) for the other indices, we obtain
\[
 \norm{y_i}^2\le\tfrac12+D_N+O\left(\frac{N-i+1}{N}\right)
 \qquad(1\le i\le n).
\]
By \eqref{eq:near} and Lemma~\ref{lem:rows}, the term with \(D_N\)
costs \(O(1)\) after weighting by \(\ell_i\), and the last term costs
\(O(\log N)\). Consequently
\[
 \ip{y}{(I-U)y}=\sum_i\ell_i\norm{y_i}^2
       \le \tfrac12\sum_i\ell_i+O(\log N).
\]
Now \(I-M=L+I-U\) and \(\sum_i(u_i+\ell_i)=n\). Combining
\eqref{eq:matrixbound} and \eqref{eq:Lbound} with this last estimate
yields
\begin{equation}\label{eq:tracebound}
 A_Nh_N\le \frac N2-\tfrac12\tr M+o(\sqrt N).
\end{equation}

\subsection{The diagonal of the inverse}

\begin{lemma}\label{lem:trace}
For the matrix \(M=T^{-1}\) defined by \eqref{eq:energy},
\[
 \liminf_{n\to\infty}\frac{\tr M}{\sqrt n}\ge\sqrt2.
\]
\end{lemma}

\begin{proof}
Fix \(0<\eta<1/2\) and consider \(\eta n\le i\le(1-\eta)n\).
Cauchy--Schwarz gives \(1\le M_{ii}\,v^\top Tv\) whenever \(v_i=1\).
Over a short interval about \(i\), the coefficient of the difference
term is approximately \(i/2\). For an exponential of decay rate \(\rho\),
the two main contributions to the energy are of size \(1/\rho\) and
\(i\rho/2\). Accordingly, take
\[
 v_j=e^{-\rho|j-i|},\qquad \rho=\sqrt{2/i}.
\]
Extending this formula to all integer \(j\) gives the geometric sums
\[
 \sum_{j\in\mathbb Z}v_j^2
 =\frac{1+e^{-2\rho}}{1-e^{-2\rho}}\sim\frac1\rho,\qquad
 \sum_{j\in\mathbb Z}(v_{j+1}-v_j)^2
 =\frac{2(1-e^{-\rho})^2}{1-e^{-2\rho}}\sim\rho.
\]
On \(|j-i|\le n^{3/4}\), the two coefficients in \eqref{eq:energy}
are \(1+o(1)\) and \((1+o(1))i/2\), uniformly for the indicated \(i\).
The remaining terms, including the endpoint terms, contribute
\(O(n^2 e^{-c n^{1/4}})\) for some \(c>0\). It follows uniformly that
\[
 v^\top Tv\le(1+o(1))\left(\rho^{-1}+i\rho/2\right)
            =(1+o(1))\sqrt{2i}.
\]
Summing the resulting bounds for \(M_{ii}\) and using positivity on
the omitted indices yields
\[
 \liminf_{n\to\infty}\frac{\tr M}{\sqrt n}
 \ge \int_\eta^{1-\eta}\frac{dt}{\sqrt{2t}}
 =\sqrt2\bigl(\sqrt{1-\eta}-\sqrt\eta\bigr).
\]
Letting \(\eta\downarrow0\) proves the claim.
\end{proof}

All errors in \eqref{eq:tracebound} are uniform under the restriction
following \eqref{eq:budget}. The excluded trajectories already satisfy
\(A_N h_N<N/2-2\sqrt N\). Lemma~\ref{lem:trace} therefore gives
\begin{equation}\label{eq:upper}
 A_N W_N\le \frac N2-\sqrt{\frac N2}+o(\sqrt N),\qquad
 \liminf_{N\to\infty}N^{3/2}(1/N-W_N)\ge\sqrt2.
\end{equation}

\section{An exponential profile for the projections}\label{sec:profile}

For the reverse inequality we will use a function whose nonlinear part
is half the squared distance to a convex hull. Its gradient at a point
is the residual from projection onto that hull. We first construct the
projections and prove all the supporting inequalities needed to realize
them simultaneously. The notation from the upper bound, apart from
\(A_i\), will no longer be needed.

\subsection{The profile and its moments}

Use the real Hilbert space of square summable sequences, with
orthonormal basis \(e_0,e_1,\ldots\), to describe a family of vectors.
For each horizon the problem will be posed on a finite-dimensional
space. Set
\[
 v_l=\frac{e_l}{\sqrt2}\quad(l\ge1),\qquad
 X_i=\frac1{A_i}\sum_{l=1}^i l v_l,\qquad
 \epsilon_i=i^{-1/2},\qquad
 t_{il}=(l-i-\tfrac12)\epsilon_i.
\]
The distance between any two distinct \(v_l\) is one. The \(l\)th
coordinate of \(X_i\) is \(\sqrt2\,l/[i(i+1)]\) times the indicator
of \(t_{il}<0\). The half-step shift places the jump midway between
two coordinates.

Let \(\lambda=\sqrt2\) and define
\[
 E(t)=e^{-\lambda|t|},\qquad
 Q(t)=-\tfrac12\sgn(t)E(t),\qquad
 P(t)=\frac{\lambda}{2}\int_t^\infty E(s)\,ds .
\]
Then \(P(0)=1/2\), \(P'=-\lambda E/2\), and
\(P(t)+Q(t)=\one_{\{t<0\}}\) for \(t\ne0\).
Thus the smoothed cutoff \(P\) is obtained by integrating the
exponential from Lemma~\ref{lem:trace} in the coordinate \(t_{il}\).

Fix a parameter and constants
\begin{equation}\label{eq:parameters}
 0<\delta<\lambda/8,\qquad
 b=\frac{13}{16\lambda}-\frac{\lambda}{8}+\delta
   =\frac{9}{16\lambda}+\delta,\qquad d=\tfrac14 .
\end{equation}
The choice of \(b\) will follow from the comparison with the immediately
preceding projection. All sufficiently large index thresholds below
may depend on \(\delta\). Write
\[
 P_i(t)=P(t)-b\epsilon_i E(t),\qquad
 F_i(t)=Q(t)+b\epsilon_i E(t).
\]
Define \(R_i,G_i\) with zero \(e_0\) component and coordinates
\begin{equation}\label{eq:coordinates}
 R_i(l)=\frac{\sqrt2\,l}{i(i+1)}P_i(t_{il}),\qquad
 G_i(l)=\frac{\sqrt2\,l}{i(i+1)}F_i(t_{il})\qquad(l\ge1).
\end{equation}
These vectors are square summable by exponential decay at \(+\infty\),
and \(R_i+G_i=X_i\). For all large \(i\), \(G_i(l)>0\) for \(l\le i\)
and \(G_i(l)<0\) for \(l>i\).

We record a summation observation for later use. With
\(\epsilon=\epsilon_i\), the grid \(t=t_{il}\), \(l\ge1\), consists
of half-integer multiples of \(\epsilon\) starting at
\((1/2-i)\epsilon\). In sums weighted by \(\epsilon\), the tails of
functions bounded by \(C(1+|t|)^k E(t)\) are uniformly small as the
cutoff tends to infinity. Indeed each unit interval contains at most
\(1+1/\epsilon\) points, and the resulting series of tail bounds
converges. On bounded intervals we may take Riemann sum limits for
functions converging locally uniformly away from finitely many
discontinuities and uniformly bounded near them, by first deleting
small intervals around these points. We use the weight
\begin{equation}\label{eq:gridweight}
 \omega_i(t)=\left(\frac{1+\epsilon t+\epsilon^2/2}{1+\epsilon^2}\right)^2
            =\left(\frac{l}{i+1}\right)^2
 \qquad(t=t_{il}).
\end{equation}

\begin{lemma}\label{lem:moments}
As \(i\to\infty\),
\begin{equation}\label{eq:moments}
 S_i:=\ip{G_i}{R_i}=\left(\frac1{2\lambda}+o(1)\right)i^{-3/2},
 \qquad
 \norm{G_i}^2=\left(\frac1{2\lambda}+o(1)\right)i^{-3/2}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:coordinates} and \eqref{eq:gridweight},
\begin{align*}
 i^{3/2}S_i&=2\epsilon\sum_{l\ge1}\omega_i(t) F_i(t)P_i(t)
       \longrightarrow 2\int_{\R} QP,\\
 i^{3/2}\norm{G_i}^2&=2\epsilon\sum_{l\ge1}\omega_i(t)F_i(t)^2
       \longrightarrow 2\int_{\R} Q^2.
\end{align*}
The preceding summation observation applies since \(P_i\) is bounded
and \(F_i\) is bounded by a constant times \(E\). Now
\(\int_{\R}Q^2=1/(4\lambda)\) and
\(\int_{-\infty}^0 Q=1/(2\lambda)\). Using
\(QP=Q\one_{\{t<0\}}-Q^2\) gives both limits.
\end{proof}

By Lemma~\ref{lem:moments}, \(S_i>0\) for all sufficiently large \(i\).
For these indices let \(\alpha_i\) be the positive solution of
\(d\alpha_i+\alpha_i^2=S_i\). Put
\begin{equation}\label{eq:lift}
 r_i=R_i-\alpha_i e_0,\qquad p_i=X_i-r_i=G_i+\alpha_i e_0,\qquad
 v_*=d e_0 .
\end{equation}
Then \(\alpha_i=O(i^{-3/2})\) and
\begin{equation}\label{eq:contact}
 \ip{p_i}{r_i}=S_i-\alpha_i^2=d\alpha_i=\ip{p_i}{v_*}.
\end{equation}
Thus a common point \(v_*\) belongs to each proposed supporting
hyperplane. To put the other \(r_j\) on the correct side we need
\(\ip{p_i}{r_j-r_i}<0\) for \(j\ne i\).

\subsection{Projection comparisons at short distances}

For distinct \(i,j\), abbreviate
\[
 \epsilon=\epsilon_i,\qquad m=j-i,\qquad h=m\epsilon,\qquad
 D=\frac{i(i+1)}{j(j+1)},\qquad t'=t_{jl}=(t-h)(1+h\epsilon)^{-1/2},
\]
where \(t=t_{il}\). The quantity we will estimate is
\begin{equation}\label{eq:comparison}
 \mathcal J_{ij}:=\frac{i^2}{2}\ip{G_i}{R_j-R_i}
 =\sum_{l\ge1}\omega_i(t) F_i(t)\bigl[D P_j(t')-P_i(t)\bigr].
\end{equation}
The hardest comparisons occur when \(h\) tends to zero, because
the first-order term from translating \(P\) cancels by symmetry.

\begin{lemma}\label{lem:short}
Along any sequence with \(i\to\infty\), \(m\ne0\), and
\(|m|/\sqrt i\to0\), we have
\begin{equation}\label{eq:short}
 \mathcal J_{ij}=\epsilon
 \left[m\left(b-\frac{13}{16\lambda}\right)
            -\frac{\lambda m^2}{8}+o(m^2)\right].
\end{equation}
In particular, this expansion holds for each fixed nonzero integer \(m\).
\end{lemma}

\begin{proof}
We have \(\epsilon\le|h|\to0\) and \(m/i=h\epsilon\). First we show that
\begin{align}
 D P_j(t')-P_i(t)
  &=-hP'(t)+\tfrac12 h^2 P''(t) \notag\\
  &\quad + h\epsilon\bigl[-\tfrac12 tP'(t)-2P(t)+bE'(t)\bigr]
          +\mathcal R(t),\label{eq:taylor}\\
 \epsilon\sum_{l\ge1}\omega_i(t)|F_i(t)\mathcal R(t)|
  &=o(h^2).\label{eq:remainder}
\end{align}
All derivatives here are evaluated at nonzero grid points. The changes
of scale satisfy
\begin{align*}
 D&=1-2h\epsilon+O(h^2\epsilon^2+|h|\epsilon^3),\\
 \epsilon_j&=\epsilon+O(|h|\epsilon^2),\\
 t'-t&=-h-\tfrac12 h\epsilon t+O\bigl(h^2\epsilon(1+|t|)\bigr).
\end{align*}
If \(t\) and \(t'\) lie on the same half-line, expand \(P\) to second
order and \(E\) to first order at \(t\). The respective remainders are
bounded by \(C|t'-t|^3\) and \(C|t'-t|^2\), since the required higher
derivatives are bounded on each half-line. Substituting the scale
changes into \(D[P(t')-b\epsilon_j E(t')]-P_i(t)\) gives
\eqref{eq:taylor} with
\(|\mathcal R(t)|\le C|h|^3(1+|t|)^3\), using \(\epsilon\le|h|\).
If the interval crosses zero, then \(|t|\le |h|\) by the formula for
\(t'\). The Lipschitz bounds for \(P'\) and \(E\) give
\(|\mathcal R(t)|=O(h^2+\epsilon|h|)=O(h^2)\) on these points.
Their total grid weight is \(O(|h|+\epsilon)\). Together with the
exponential tail bound, this proves \eqref{eq:remainder}.

Next expand
\[
 \omega_i(t) F_i(t)
 = Q(t)+\epsilon\bigl(2tQ(t)+b E(t)\bigr)
   +O\bigl(\epsilon^2(1+t^2)E(t)\bigr).
\]
In the product with \eqref{eq:taylor}, the first term \(-hQP'\)
requires more than ordinary Riemann sum convergence when \(|m|=1\).
On the full grid of half-integer multiples of \(\epsilon\) the sum
of \(QP'\) vanishes exactly by oddness. The omitted negative tail,
weighted by \(\epsilon\), is \(O(e^{-c/\epsilon})\) for some \(c>0\).
Its product with \(h\) is \(o(h^2)\) since \(|h|\ge\epsilon\).
The terms of orders \(h^2\) and \(h\epsilon\) admit ordinary Riemann
sum limits since \(|h|\epsilon\le h^2\). The remaining products, apart
from \eqref{eq:remainder}, contribute
\(O(|h|\epsilon^2+h^2\epsilon)=o(h^2)\) to the weighted sum.
It follows from \eqref{eq:comparison} that
\begin{align*}
 \epsilon\mathcal J_{ij}
 &=\tfrac12 h^2\int_{\R} QP''\\
 &\quad+h\epsilon\int_{\R}
     \left[-\tfrac52 tQP'-2QP+b(QE'-EP')\right]+o(h^2).
\end{align*}
Using \(P'=-\lambda E/2\), \(E'=-\lambda\sgn(t)E\) off zero,
\(\int_{\R} E^2=1/\lambda\), and
\(\int_{\R}|t|E^2=1/(2\lambda^2)\), we obtain
\[
 \int_{\R}QP''=-\frac{\lambda}{4},\quad
 \int_{\R} tQP'=\frac{1}{8\lambda},\quad
 \int_{\R} QP=\frac{1}{4\lambda},\quad
 \int_{\R}(QE'-EP')=1.
\]
The coefficient of \(h\epsilon\) is therefore
\(b-5/(16\lambda)-1/(2\lambda)=b-13/(16\lambda)\).
Substitute \(h=m\epsilon\) and divide by \(\epsilon\) to obtain
\eqref{eq:short}.
\end{proof}

\subsection{Simultaneous supporting inequalities}

\begin{proposition}\label{prop:support}
There is an integer \(I\) such that, for all \(i,j\ge I\) with \(j\ne i\),
\[
 \ip{p_i}{r_j-r_i}<0,\qquad \ip{p_i}{v_*-r_i}=0.
\]
\end{proposition}

\begin{proof}
The equality is \eqref{eq:contact}. For the strict inequality,
\begin{equation}\label{eq:liftcost}
 \ip{p_i}{r_j-r_i}
 =2i^{-2}\mathcal J_{ij}+\alpha_i(\alpha_i-\alpha_j)
 \le 2i^{-2}\mathcal J_{ij}+O(i^{-3}),
\end{equation}
since \(\alpha_j>0\). Suppose there is a sequence of violations with
\(\min(i,j)\to\infty\). Pass to a subsequence on which
\(h=(j-i)/\sqrt i\) converges in the extended real line.

\smallskip
\noindent\emph{Case \(h\to0\).}
By \eqref{eq:parameters},
\(\lvert b-13/(16\lambda)\rvert=\lambda/8-\delta\).
As \(m\) is a nonzero integer, \(|m|\le m^2\), so
Lemma~\ref{lem:short} gives
\[
  \mathcal J_{ij}\le\epsilon\bigl[-\delta m^2+o(m^2)\bigr].
\]
The coefficient is exactly \(-\delta\) in the leading bracket when
\(m=-1\). This explains the lower endpoint \(9/(16\lambda)\) for
our choice of \(b\). Even for a single step, the negative term in
\eqref{eq:liftcost} has magnitude at least \(\delta i^{-5/2}\)
eventually, which dominates the \(O(i^{-3})\) error.

\smallskip
\noindent\emph{Case \(h\to z\in\R\setminus\{0\}\).}
Now \(D\to1\) and \(t'\to t-z\) uniformly on bounded intervals.
The summand in \eqref{eq:comparison} is bounded by
\(C(1+t^2)E(t)\). Consequently
\[
 \epsilon\mathcal J_{ij}\longrightarrow
 J(z):=\int_{\R} Q(t)\bigl[P(t-z)-P(t)\bigr]\,dt.
\]
We have \(J(0)=0\), and boundedness of \(P'\) and integrability of \(Q\)
justify differentiation under the integral. By symmetry,
\[
 J'(z)=\frac{\lambda}{2}\int_0^\infty Q(t)
                       \bigl[E(t-z)-E(-t-z)\bigr]\,dt.
\]
For \(z>0\) the bracket is strictly positive for \(t>0\), where
\(Q(t)<0\). Thus \(J'(z)<0\) for \(z>0\), and by oddness of \(J'\)
we have \(J'(z)>0\) for \(z<0\). It follows that \(J(z)<0\) for every
nonzero \(z\).

\smallskip
\noindent\emph{Case \(|h|\to\infty\).}
We claim that the first part of the weighted sum satisfies
\[
 \epsilon\sum_{l\ge1}\omega_i(t) F_i(t)D P_j(t')\longrightarrow0 .
\]
When \(h\to+\infty\), we have \(D\le1\) and \(t'\to-\infty\) uniformly
on bounded \(t\)-intervals. Indeed, \((j-i)/\sqrt j\to\infty\), as is
seen by considering \(j\le2i\) and \(j>2i\) separately. Thus
\(P_j(t')\to1\) there, and the sum without the factor \(D\) tends to
\(\int_{\R}Q=0\). When \(h\to-\infty\) and \(j\ge i/2\), we have
\(D\le4\), \(t'\to+\infty\) on bounded intervals, and \(P_j(t')\to0\).
The same tail estimate applies in both cases.

For \(j<i/2\), split the sum at \(l=3i/4\). Below the split,
\(E(t)\le e^{-\lambda\sqrt i/4}\), \(\omega_i(t)\) is bounded, and
there are at most \(i\) terms. Above the split, \(t'\ge c\sqrt i\)
for some \(c>0\) and all large \(i\), so
\(|P_j(t')|\le C e^{-c'\sqrt i}\) for some \(c'>0\).
Since \(\epsilon\sum_l\omega_i(t)|F_i(t)|\) is bounded, both parts
vanish even with \(D\le 2i^2\). This proves the claim. The subtracted
part of \eqref{eq:comparison}, weighted by \(\epsilon\), tends to
\(\int_{\R}QP=1/(4\lambda)\). Thus
\(\epsilon\mathcal J_{ij}\to-1/(4\lambda)\).

In the last two cases \(2i^{-2}\mathcal J_{ij}\) is asymptotic to
a negative constant times \(i^{-3/2}\). In every case
\eqref{eq:liftcost} is eventually strictly negative, contradicting
the assumed sequence of violations.
\end{proof}

\section{Matching Frank--Wolfe instances}\label{sec:lower}

There are two convex sets in the construction. The hull of the
\(r_i\) and \(v_*\) determines the objective through squared distance.
A second polytope is the feasible set for the algorithm. We assign
heights to its generating points so that linear minimization selects
the desired sequence. An auxiliary quadratic term controls the first
finitely many steps, before Proposition~\ref{prop:support} applies.

\subsection{Heights for the oracle}

For all sufficiently large \(i\), set
\begin{align}
 B_i&=\ip{p_i}{v_*}=d\alpha_i,\notag\\
 H_i&=-\ip{p_i}{v_{i+1}}
   =\frac1i\left(\frac12-\frac b{\sqrt i}\right)e^{-\lambda/(2\sqrt i)}.
   \label{eq:H}
\end{align}
Equations \eqref{eq:moments}, \eqref{eq:contact}, and \eqref{eq:H} give
\begin{equation}\label{eq:heights}
 \begin{aligned}
 B_i&=\left(\frac1{2\lambda}+o(1)\right)i^{-3/2},\\
 H_i&=\frac1{2i}-\left(b+\frac{\lambda}{4}\right)i^{-3/2}+O(i^{-2}).
 \end{aligned}
\end{equation}
Let \(I\) be sufficiently large for Proposition~\ref{prop:support},
allowing further increases independent of \(N\). For \(I\le i<N\)
define the desired score \(q_i\) and the height \(\beta_{i+1}\) by
\begin{equation}\label{eq:scores}
 q_i=\begin{cases}
 0,& i<N^{3/4},\\
 B_i,& i\ge N^{3/4},
 \end{cases}
 \qquad
 \beta_{i+1}=H_i+q_i .
\end{equation}
Choosing \(q_i=B_i\) gives the same score as \(v_*\). At early indices
a distant future vertex can have height as small as order \(1/N\),
below \(B_i\). Choosing \(q_i=0\) there ensures feasibility at a total
cost \(o(\sqrt N)\) in the weighted error.

\begin{lemma}\label{lem:oracle}
For \(I\) sufficiently large and all sufficiently large \(N>I\),
each \(i\) with \(I\le i<N\) satisfies
\[
 \min_{I\le j<N}\bigl\{\ip{p_i}{v_{j+1}}+\beta_{j+1}\bigr\}
 =\ip{p_i}{v_{i+1}}+\beta_{i+1}=q_i\le B_i .
\]
\end{lemma}

\begin{proof}
By \eqref{eq:heights} we may take \(I\) so large that
\begin{equation}\label{eq:numeric}
 H_i\ge0.48/i,\qquad 0<B_i\le0.36\,i^{-3/2}\qquad(i\ge I).
\end{equation}
For \(j<i\), \(G_i(j+1)>0\) and \(H_j\ge0.48/i>B_i\). Equality
at \(j=i\) follows from \eqref{eq:scores}. For \(j=i+m\), \(m\ge1\),
\eqref{eq:coordinates} gives
\[
 -\ip{p_i}{v_{j+1}}
 =H_i\frac{j+1}{i+1}e^{-\lambda m/\sqrt i}.
\]
Both factors in the product for \(iH_i\) in \eqref{eq:H} are positive
and increasing for large \(i\). Hence
\[
 \frac{-\ip{p_i}{v_{j+1}}}{H_j}
 \le \frac ji\frac{j+1}{i+1}e^{-\lambda m/\sqrt i}
 \le e^{2m/i-\lambda m/\sqrt i}\le e^{-m/\sqrt i}
\]
after increasing \(I\). The score is at least \(H_j(1-e^{-m/\sqrt i})\),
which suffices if \(q_i=0\).

Suppose \(q_i=B_i\). For \(m\le i/10\), the lower bound on the score
is at least
\[
 \frac{0.48}{1.1i}\,\frac{0.9}{\sqrt i}>0.36\,i^{-3/2},
\]
using \(1-e^{-1/\sqrt i}\ge0.9/\sqrt i\) for large \(i\).
For \(m>i/10\) it is at least
\((0.48/N)(1-e^{-\sqrt i/10})\ge0.24/N\).
Since \(i\ge N^{3/4}\), we have \(B_i\le0.36 N^{-9/8}<0.24/N\)
for all sufficiently large \(N\). This treats all competing points.
\end{proof}

\subsection{The objective and feasible polytope}

Take \(a=1/4\) and let \(D_0=I^{-3/2}\). Increase \(I\ge2\) one last
time so that
\begin{equation}\label{eq:initial}
 \norm{X_I}^2\le\tfrac18,\qquad
 D_0+\ip{p_I}{X_I}<\frac{a^2}{2I}.
\end{equation}
This is possible since
\(\norm{X_I}^2=\sum_{l=1}^I l^2/(2A_I^2)=O(I^{-1})\) and
\(\ip{p_I}{X_I}=B_I+\norm{p_I}^2=O(I^{-3/2})\) by
\eqref{eq:moments}--\eqref{eq:contact}. Fix this \(I\) for the rest
of the construction.

For \(N>I\), take the Euclidean subspace
\[
 \mathcal E=\operatorname{span}\{e_0,\ldots,e_N,r_I,\ldots,r_N\}
\]
with the inherited inner product, and let
\(K=\conv\{v_*,r_I,\ldots,r_N\}\subset\mathcal E\).
Although the \(r_i\) were defined by infinite sequences, the listed
generators span a space of dimension at most \(2N-I+2\).
Denote the nearest point in \(K\) to \(u\in\mathcal E\) by \(\Pi u\).
Existence follows from compactness and uniqueness from strict convexity
of squared distance in the candidate point. For \(r\in K\),
\[
 r=\Pi u\quad\Longleftrightarrow\quad
 \ip{u-r}{v-r}\le0 \quad\text{for all }v\in K.
\]
Necessity follows by differentiating along the segment from \(r\) to
\(v\), and sufficiency by expanding \(\norm{u-v}^2\).
By Proposition~\ref{prop:support} and linearity in \(v\), we obtain
\begin{equation}\label{eq:projections}
 \Pi X_i=r_i,\qquad X_i-\Pi X_i=p_i \qquad(I\le i\le N).
\end{equation}

On \(\mathcal E\times\R^{I-1}\times\R\) with the Euclidean product
norm, choose \(M>0\) and set
\[
 F_M(u,z,t)=\phi(u)+\tfrac12\norm{z}^2+Mt,\qquad
 \phi(u)=\tfrac12\dist(u,K)^2 .
\]
Write \(p(u)=u-\Pi u\), so that \(p(X_i)=p_i\) for \(I\le i\le N\).
The projection inequalities at \(u,v\) imply
\(\ip{p(u)-p(v)}{\Pi u-\Pi v}\ge0\), whence
\[
 \norm{p(u)-p(v)}^2\le \ip{p(u)-p(v)}{u-v}.
\]
Moreover,
\[
 \phi(v)-\phi(u)-\ip{p(u)}{v-u}
 =\tfrac12\norm{p(v)-p(u)}^2-\ip{p(u)}{\Pi v-\Pi u}\ge0.
\]
Using \(\Pi u\) as a candidate at \(v\) bounds the same difference by
\(\norm{v-u}^2/2\). Thus \(\phi\) is differentiable and convex with
\(1\)-Lipschitz gradient \(p(u)\). It follows that \(F_M\) is
convex with globally \(1\)-Lipschitz gradient
\((p(u),z,M)\).

Let \(f_1,\ldots,f_{I-1}\) denote the standard basis of the second
factor, with \(f_0=f_I=0\) by convention. Define
\[
 z_l=a\left(f_l-\frac{l-1}{l}f_{l-1}\right)\quad(1\le l\le I),
 \qquad z_0=-\tfrac a4 f_1 .
\]
Let \(C_M\) be the convex hull of the points
\begin{equation}\label{eq:vertices}
 \begin{aligned}
 s_*&=(v_*,0,0),\\
 s_l&=(X_I,z_l,D_0/M) &&(0\le l\le I),\\
 s_l&=(v_l,0,\beta_l/M) &&(I<l\le N).
 \end{aligned}
\end{equation}
All heights are nonnegative and \(v_*\in K\). Hence \(s_*\) minimizes
\(F_M\) on \(C_M\) with value zero. The full ambient dimension is at
most \(2N+2\).

\subsection{Verification of the entire trajectory}

\begin{lemma}\label{lem:path}
For all sufficiently large \(N\) and every \(M>0\), starting at
\(x_0=s_0\), the points \(s_1,\ldots,s_N\) in \eqref{eq:vertices}
are admissible successive oracle choices for \(F_M\) on \(C_M\).
For \(I\le i\le N\) the first two coordinates of \(x_i\) are \((X_i,0)\).
\end{lemma}

\begin{proof}
At a state \((u,z,t)\), the oracle score of \((v,w,\beta/M)\) is
\[
 \ip{p(u)}{v}+\ip{z}{w}+\beta .
\]
By linearity it suffices to compare the generating points of \(C_M\).
We compute the iterates produced by the proposed choices and check the
scores at each of them.

For \(1\le k\le I\) the first coordinate of \(x_k\) is \(X_I\).
The second coordinate telescopes by \eqref{eq:mean} to
\[
 \bar z_k=\frac1{A_k}\sum_{l=1}^k lz_l
          =\frac{2a}{k+1} f_k .
\]
In particular \(\bar z_I=0\). From \(x_0\) through \(x_I\) we have
\(p(u)=p_I\) by \eqref{eq:projections}. The score of \(s_*\)
is \(B_I>0\), and the scores of \(s_l\) for \(l>I\) are nonnegative
by Lemma~\ref{lem:oracle}. For \(0\le l\le I\) the contributions from
the first and last coordinates sum to \(D_0+\ip{p_I}{X_I}\).

At \(x_0\), \(\ip{z_0}{z_1}=-a^2/4\), whereas
\(\ip{z_0}{z_l}\ge0\) for \(l=0\) or \(2\le l\le I\). Thus \(s_1\)
has minimum score, strictly negative by \eqref{eq:initial}.
At \(x_k\) for \(1\le k<I\),
\[
 \ip{\bar z_k}{z_{k+1}}=-\frac{2a^2 k}{(k+1)^2}
 \le -\frac{a^2}{I},
\]
since \(2k\ge k+1\) and \(k+1\le I\). Among \(1\le l\le I\) only
\(z_{k+1}\) has a negative \(f_k\) coefficient. The contribution for
\(s_0\) is zero if \(k>1\) and \(-a^2/4\) if \(k=1\), in which case
the contribution for \(s_2\) is \(-a^2/2\). Again \eqref{eq:initial}
ensures that \(s_{k+1}\) attains the minimum with a negative score.

For \(i\ge I\), the first two coordinates are \((X_i,0)\) by
\eqref{eq:mean}, since \(A_I X_I=\sum_{l=1}^I l v_l\) and all later
second coordinates vanish. At \(I\le i<N\), Lemma~\ref{lem:oracle}
and \eqref{eq:projections} imply that \(s_{i+1}\) attains the minimum
score \(q_i\) among \(s_*\) and the \(s_l\) with \(l>I\). All remaining
scores equal \(D_0+\ip{p_i}{X_I}\ge D_0\), as \(G_i(l)>0\) for
\(l\le I\). By \eqref{eq:numeric}, \(q_i\le B_i\le0.36\,i^{-3/2}<D_0\).
This verifies every oracle choice.
\end{proof}

\subsection{Diameter normalization and the limiting constant}

First omit the last coordinate in \eqref{eq:vertices}. The points
indexed by \(l>I\) have pairwise distance one and squared distance
\(1/2+d^2\) from \(s_*\). For \(0\le l\le I\) we have
\(\norm{z_l}^2\le2a^2\), so two such points have squared distance at
most \(8a^2\). By orthogonality their squared distances to a point
indexed by \(l>I\) and to \(s_*\) are at most
\[
 \norm{X_I}^2+2a^2+\tfrac12,\qquad
 \norm{X_I}^2+2a^2+d^2,
\]
respectively. All these bounds are at most one by \eqref{eq:initial}.

Let \(\beta_{\max}=\max\{0,D_0,\beta_{I+1},\ldots,\beta_N\}\).
Restoring the last coordinate gives
\[
 \diam C_M\le L_M:=\left(1+\frac{\beta_{\max}^2}{M^2}\right)^{1/2},
\]
because a difference of two convex combinations is a convex combination
of pairwise differences. Use the scaled data
\[
 \widehat C_M=C_M/L_M,\qquad
 \widehat F_M(x)=L_M^{-2}F_M(L_M x),\qquad \widehat x_0=s_0/L_M .
\]
The gradient at corresponding points is divided by \(L_M\), preserving
the gradient Lipschitz bound. All oracle scores are divided by \(L_M^2\),
so the updates give \(\widehat x_i=x_i/L_M\) and the objective error
is divided by \(L_M^2\).

By Lemma~\ref{lem:path}, \eqref{eq:mean}, and \eqref{eq:projections},
the unscaled error at \(x_N\) is independent of \(M\). For fixed \(N\)
we may therefore send \(M\to\infty\) in the lower bounds for the
supremum \eqref{eq:worst}. This gives
\begin{equation}\label{eq:lower}
 W_N\ge \tfrac12\norm{p_N}^2+
 \frac{A_I D_0+\displaystyle\sum_{i=I}^{N-1}(i+1)(H_i+q_i)}{A_N}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Keep \(\delta\) and the corresponding \(I\) fixed. By
\eqref{eq:numeric} the cost of the zero scores in \eqref{eq:scores}
is bounded by
\[
 \sum_{I\le i<N^{3/4}} (i+1) B_i=O(N^{3/8})=o(\sqrt N).
\]
Since \(\lambda/4=1/(2\lambda)\), the two terms of that size in
\eqref{eq:heights} cancel, giving
\[
 (i+1)(H_i+B_i)=\tfrac12-b i^{-1/2}+o(i^{-1/2}).
\]
By integral comparison,
\(\sum_{i=I}^{N-1} i^{-1/2}=2\sqrt N+O_I(1)\). The sum of the
remainders is \(o(\sqrt N)\), as their tail is bounded in absolute
value by any fixed positive multiple of \(i^{-1/2}\) for all sufficiently
large \(i\). Hence the numerator of the fraction in \eqref{eq:lower}
is \(N/2-2b\sqrt N+o(\sqrt N)\). The remaining term in that bound
contributes at the same order as the correction after division by
\(A_N\). Indeed, by \eqref{eq:moments} and \eqref{eq:lift},
\[
 \tfrac12\norm{p_N}^2=\tfrac12\bigl(\norm{G_N}^2+\alpha_N^2\bigr)
   =\left(\frac1{4\lambda}+o(1)\right)N^{-3/2}.
\]
Using \(A_N=N(N+1)/2\) in \eqref{eq:lower} now gives
\[
 \limsup_{N\to\infty} N^{3/2}(1/N-W_N)
 \le 4b-\frac1{4\lambda}
 =\frac2{\lambda}+4\delta=\sqrt2+4\delta.
\]
We may let \(\delta\downarrow0\) because this holds for every fixed
\(\delta\in(0,\lambda/8)\). The lower limit in \eqref{eq:upper}
then proves the theorem.
\end{proof}

\section{Discussion}

The trace estimate identifies why the first correction has relative
order \(N^{-1/2}\). At index \(i\), balancing the squared values and
the weighted squared differences gives a length of order \(\sqrt i\)
and a diagonal contribution of order \(i^{-1/2}\). Summing those
contributions produces a loss of order \(\sqrt N\) in the weighted
error \(A_N W_N\). The lower bound also shows why the precise shape of
the cutoff matters. At separation one, the change in scale of the
profile and the second-order effect of its translation are comparable.
Their balance fixes the admissible correction in
Lemma~\ref{lem:short}.

The examples use a growing dimension and permit ties in linear
minimization. The upper bound applies in every fixed dimension as well.
Determining how small a dimension suffices to attain the two-term
expansion would clarify the role of the many nearly equidistant
oracle points in this construction.

\bibliographystyle{plain}
\bibliography{refs}

@article{FrankWolfe1956,
  author  = {Frank, Marguerite and Wolfe, Philip},
  title   = {An algorithm for quadratic programming},
  journal = {Naval Research Logistics Quarterly},
  year    = {1956},
  volume  = {3},
  number  = {1-2},
  pages   = {95--110},
  doi     = {10.1002/nav.3800030109}
}

@inproceedings{Jaggi2013,
  author    = {Jaggi, Martin},
  title     = {Revisiting {Frank--Wolfe}: Projection-free sparse convex optimization},
  booktitle = {Proceedings of the 30th International Conference on Machine Learning},
  series    = {Proceedings of Machine Learning Research},
  volume    = {28},
  publisher = {PMLR},
  pages     = {427--435},
  year      = {2013},
  url       = {https://proceedings.mlr.press/v28/jaggi13.html}
}

@article{DroriTeboulle2014,
  author  = {Drori, Yoel and Teboulle, Marc},
  title   = {Performance of first-order methods for smooth convex minimization:
             a novel approach},
  journal = {Mathematical Programming},
  volume  = {145},
  pages   = {451--482},
  year    = {2014},
  doi     = {10.1007/s10107-013-0653-0}
}

@article{TaylorInterpolation,
  author  = {Taylor, Adrien B. and Hendrickx, Julien M. and Glineur, Fran{\c{c}}ois},
  title   = {Smooth strongly convex interpolation and exact worst-case
             performance of first-order methods},
  journal = {Mathematical Programming},
  volume  = {161},
  pages   = {307--345},
  year    = {2017},
  doi     = {10.1007/s10107-016-1009-3}
}

@article{TaylorComposite,
  author  = {Taylor, Adrien B. and Hendrickx, Julien M. and Glineur, Fran{\c{c}}ois},
  title   = {Exact worst-case performance of first-order methods for
             composite convex optimization},
  journal = {SIAM Journal on Optimization},
  volume  = {27},
  number  = {3},
  pages   = {1283--1313},
  year    = {2017},
  doi     = {10.1137/16M108104X}
}

@article{LunerGrimmer2026,
  author  = {Luner, Alan and Grimmer, Benjamin},
  title   = {Performance estimation for smooth and strongly convex sets},
  journal = {Mathematical Programming},
  year    = {2026},
  doi     = {10.1007/s10107-026-02373-x},
  note    = {Published online, \url{https://doi.org/10.1007/s10107-026-02373-x}}
}

@misc{HeMoWang2026,
  author = {He, Dongxuan and Mo, Lucca and Wang, Alex L.},
  title  = {Performance estimation for horizon-independent and
            non-{Euclidean} algorithm design},
  year   = {2026},
  note   = {Preprint, \href{https://arxiv.org/abs/2612.33445}{arXiv:2612.33445}}
}
\end{document}